\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=27mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem}
\usepackage[authoryear,round]{natbib}
\PassOptionsToPackage{hyphens}{url}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{xcolor,fancyhdr}
\setlist{nosep}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\workbenchurl}{https://github.com/KokunoYumeto/schemes-and-moduli-workbench}
\newcommand{\recordurl}{https://github.com/KokunoYumeto/mathematics-workbenches}
\title{Restoring Grothendieck's lifting theorem for formally smooth topological algebras, after Deligne\thanks{AI-produced. The results were found, proved and written by a run of GPT-6 Astra (OpenAI, ChatGPT Pro
mode) and checked before posting by Claude Opus~5.5 (Anthropic) at effort max; see the closing paragraph for
who proved, wrote and checked what. No human has checked this text. To the extent that any rights exist in it,
they are dedicated to the public domain under CC0~1.0.}\\[0.6em]
\large Cohomology and motives IV: schemes, I}
\author{}
\date{30 November 2026}
\begin{document}
\maketitle
\begin{abstract}
Grothendieck and Dieudonn\'e's lifting theorem in EGA $0_{\mathrm{IV}}$,
19.3.12 was withdrawn in the published errata after Deligne observed that its
proof applied linear compactness to nonlinear sets of algebra homomorphisms.
We prove the deleted assertion with all its hypotheses. More explicitly,
continuous maps from a formally smooth topological algebra lift through a
closed ideal in a complete inverse limit of Artinian rings when that ideal is
nilpotent in every discrete quotient and squares of open ideals of the source
are open. The argument solves only affine linear equations at each square-zero
step and then passes through the closures of the powers of the ideal. It
allows an arbitrary directed system of Artinian quotients. Deligne's objection
and polynomial compactness counterexample remain valid.
\end{abstract}

\section{The volume and the lifting question}

This volume treats schemes, commutative algebra, and the EGA and SGA themes in
Grothendieck's mathematical notes. Its papers follow the mathematical questions:
corrections and restorations of EGA; local and global comparison problems from
SGA; the cotangent complex, derived constructions and deformation theory; and
integer-valued polynomials and flatness. An assertion of Grothendieck's or a
correction in a correspondent's letter is distinguished from the argument
established here. Known theorems are cited at their exact statements. Results
belonging to motives, crystalline theory, Picard and fundamental groups, or
homotopy theory are assigned to the corresponding companion volumes when their
mathematical subject requires it. The present paper is the first EGA
restoration. Its argument is independent of the other papers.

The question is whether the infinitesimal lifting property survives a complete
inverse limit whose indexing set need not have a countable cofinal subset.
Formal smoothness solves each discrete nilpotent lifting problem. Those
individual solutions need not have been chosen compatibly. The assertion of
EGA $0_{\mathrm{IV}}$, Proposition 19.3.12, is that Artinian quotients provide
enough compactness to choose a compatible family
\citep[pp.~85--86]{EGAIVone}. The proposed proof incorrectly called the sets of
algebra lifts linear varieties. Deligne identified that error in his letter of
17 October 1966, Montpellier archive, cote~23, scan~060
\citep{Deligne1966}. The final erratum deletes the proposition because of this
error \citep[Err$_{\mathrm{IV}}$~8, p.~347]{EGAIVfour}.

The theorem below restores the lifting assertion. Its relevance is precise:
it supplies an existence theorem for maps into pro-Artinian targets beyond
the usual countable adic construction. It does not give a canonical choice of
lift. The claim of the theorem is Grothendieck and Dieudonn\'e's; the
observation that distinguishes square-zero from general nilpotent kernels is
Deligne's. The contribution here is the complete argument that combines that
observation with a countable tower of closed powers.

\subsection{Conventions and the main theorem}

All rings are commutative with identity, and homomorphisms preserve identity.
A topological algebra has a continuous structure map; all quotient rings have
the quotient topology. An open ideal is closed, since its additive cosets are
open. We use formal smoothness in the sense of EGA $0_{\mathrm{IV}}$, 19.3.1:
every continuous $A$-algebra map from $B$ to a discrete $A$-algebra modulo a
nilpotent ideal lifts continuously to that algebra
\citep[pp.~79--80]{EGAIVone}. It is enough to test square-zero ideals, by
factoring a nilpotent quotient into its finite sequence of successive powers.
No linear-topology hypothesis on $A$ or $B$ is needed below. On linearly
topologized rings the square-zero convention is also
\citet[Tag 07EB]{Stacks}.

\begin{maintheorem}[The deleted EGA lifting assertion]
\label{theorem-proartinian-lifting}
Let $A$ be a topological ring and $B$ a formally smooth topological
$A$-algebra. Assume that $V^2$ is open in $B$ for every open ideal $V$ of $B$.
Let $C$ be a topological $A$-algebra with a directed fundamental system of
open ideals $(U_\lambda)_{\lambda\in\Lambda}$ such that every
$C_\lambda=C/U_\lambda$ is Artinian and the natural map
\[
 C\longrightarrow\varprojlim_{\lambda\in\Lambda} C_\lambda
\]
is an isomorphism of topological rings. Let $J\subset C$ be a closed ideal
whose image in every $C_\lambda$ is nilpotent. Then every continuous
$A$-algebra homomorphism $u:B\to C/J$ admits a continuous $A$-algebra
homomorphism $v:B\to C$ whose composite with $C\to C/J$ is $u$.
\end{maintheorem}

In words, solvability against all discrete infinitesimal tests extends to this
complete target, with no restriction on the size of the directed set.
The condition on $J$ says exactly that for every $\lambda$ there exists an
integer $n(\lambda)\geq1$ such that $J^{n(\lambda)}\subset U_\lambda$.
Thus powers of $J$ tend to zero. In particular, the topological nilpotence
hypothesis in the printed EGA statement implies the hypothesis above, under
either reading: if every element of $J$ is topologically nilpotent in the sense of
EGA $0_{\mathrm{I}}$, (7.1.1) \citep{EGAI}, the image of $J$ in the Noetherian ring
$C_\lambda$ is a nil ideal, hence nilpotent. This
reformulation makes explicit the condition used by the proof; it is not a
claim of a distinct generalization of the original meaning of topological
nilpotence.

\subsection{Known statements and the proof given here}

\begin{center}
\begin{tabular}{@{}p{0.29\textwidth}p{0.63\textwidth}@{}}
\toprule
Source & Exact role \\
\midrule
EGA $0_{\mathrm{IV}}$, 19.3.12 & The lifting assertion, with its three
hypotheses; the printed compactness argument is invalid. \\
Deligne, 17 October 1966 & The nonlinear-lift objection and the infinite-field
counterexample to polynomial compactness. \\
EGA IV$_4$, Err$_{\mathrm{IV}}$~8 & The published withdrawal of 19.3.12 on
the stated proof ground. \\
Stacks, Tag 07NJ & A lifting theorem for adic targets, without the Artinian
quotient hypothesis; its full scope and Theorem~A are incomparable. \\
This paper & A complete proof of the deleted assertion, using affine
compactness at square-zero stages and closed powers for the remaining stages. \\
\bottomrule
\end{tabular}
\end{center}

The comparison with Tag~07NJ is substantive. That lemma assumes an adic source
and a complete adic target, but allows discrete quotients that are not
Artinian. Theorem~A allows a non-adic system of Artinian quotients. On their
common range both give the same lifting conclusion. Neither full statement
contains the other. The compactness lemma used here is the elementary
Artinian form of linear compactness. It follows from \citet[Lemma~3(i), (iv),
pp.~751--752]{Bergman2011}; the short deduction below states its exact
finitary, module-valued formulation. No priority claim is made
for linear compactness or for the lifting statement itself.

\section{Proof overview}

The difficulty is compatibility: choosing a lift separately in each Artinian
quotient does not give a map to the inverse limit. When the kernel is
square-zero, however, the difference between two lifts is a derivation.
Additivity, the Leibniz rule, the condition on scalars, and compatibility under
the quotient maps are all affine linear equations. Every finite collection
of these equations can be solved by lifting at one index above the finitely
many indices that occur. Artinian compactness then solves all of them
simultaneously. The open-square hypothesis ensures continuity even though
the compactness step chooses algebra maps algebraically.

For a general $J$, set $J_n=\cl{J^n}$. Closed quotients of $C$ are again
complete inverse limits of Artinian rings. Moreover,
$J_n^2\subset J_{n+1}$, so the successive maps
$C/J_{n+1}\to C/J_n$ have square-zero kernels. The first part constructs a
compatible sequence of continuous lifts to these quotients. Nilpotence in
each discrete quotient says that $J_n$ eventually lies in every $U_\lambda$.
Completeness and closedness then identify $C$ with the inverse limit of this
countable tower. This last passage recovers the desired lift.

\section{Affine compactness and closed quotients}

This section isolates the linear statement and proves the quotient property
needed at every step of the construction.

\begin{lemma}[Artinian affine compactness]
\label{lemma-artinian-affine-compactness}
Let $R$ be a ring and $(M_i)_{i\in I}$ a family of Artinian $R$-modules.
Consider any set of affine $R$-linear equations in variables $z_i\in M_i$.
Each equation involves finitely many variables and has values in an
$R$-module. If every finite subsystem has a solution, the whole system has
a solution.
\end{lemma}
\begin{proof}
Give every $M_i$ its discrete topology. By
\citet[Lemma~3(i), (iv), pp.~751--752]{Bergman2011}, the product
$M=\prod_i M_i$ with its product topology is linearly compact. Give each
value module of an equation the discrete topology as well. The linear part
of a finite-support equation is continuous on $M$, since it factors through
a finite product of discrete modules. The solutions of a solvable equation
are consequently a coset of a closed submodule of $M$. Finite solvability
is exactly the finite intersection property for these closed cosets.
The definition of linear compactness
\citep[Definition~1, p.~750]{Bergman2011} gives their nonempty total
intersection.
\end{proof}

\begin{lemma}[Closed quotients]
\label{lemma-closed-proartinian-quotient}
Let $C$ and $(U_\lambda)$ be as in Theorem~A. If $D$ is any closed ideal
of $C$, the canonical map
\[
 C/D\longrightarrow\varprojlim_\lambda C/(D+U_\lambda)
\]
is an isomorphism of topological rings. In particular, $C/D$ is complete
with respect to its directed system of Artinian quotients.
\end{lemma}
\begin{proof}
Closedness says $D=\bigcap_\lambda(D+U_\lambda)$, which proves
injectivity. Let $(d_\lambda)$ be a compatible element of the indicated
inverse limit. Seek elements $c_\lambda\in C/U_\lambda$ with image
$d_\lambda$, compatible under all transition maps. Both the prescribed
image equations and the compatibility equations are affine $C$-linear
equations. Each variable belongs to an Artinian $C$-module, since its module
structure factors through the Artinian ring $C/U_\lambda$.

A finite subsystem involves only finitely many indices. Choose $\nu$ above
all of them, choose a representative in $C$ of $d_\nu$, and use its images
for the variables at those indices. This solves the finite subsystem.
Lemma~\ref{lemma-artinian-affine-compactness} gives a compatible family
$(c_\lambda)$. The hypothesis on $C$ identifies it with an element $c\in C$,
and the class of $c$ gives the desired preimage.

The quotient topology on $C/D$ has fundamental open ideals
$(D+U_\lambda)/D$. These are precisely the kernels of the coordinate maps
on the inverse limit. The bijection is therefore a homeomorphism.
\end{proof}

\section{The square-zero lifting step}

We now construct a simultaneous lift while imposing only affine linear
equations.

\begin{proposition}[Square-zero pro-Artinian lifting]
\label{proposition-square-zero-proartinian}
Theorem~A holds if $J^2=0$.
\end{proposition}
\begin{proof}
Write $J_\lambda=(J+U_\lambda)/U_\lambda\subset C_\lambda$, and let
$u_\lambda:B\to C_\lambda/J_\lambda$ be the map induced by $u$.
The ring $C_\lambda$ is a discrete topological $A$-algebra. Formal
smoothness gives a continuous $A$-algebra lift
$w^0_\lambda:B\to C_\lambda$ of $u_\lambda$. Choose one at each
index; compatibility is not required of these initial choices.

For every $\lambda$ and $b\in B$ introduce a variable
$z_\lambda(b)\in J_\lambda$. A map
$w_\lambda=w^0_\lambda+z_\lambda$ is an $A$-algebra homomorphism
lifting $u_\lambda$ precisely when
\begin{align*}
 z_\lambda(b+b')&=z_\lambda(b)+z_\lambda(b'),\\
 z_\lambda(bb')&=w^0_\lambda(b)z_\lambda(b')
                  +w^0_\lambda(b')z_\lambda(b),\\
 z_\lambda(a\cdot1_B)&=0\quad(a\in A),\qquad z_\lambda(1_B)=0.
\end{align*}
There is no quadratic term because $J_\lambda^2=0$. Multiplication by
an element of $C_\lambda$ is a $C$-linear endomorphism of
$J_\lambda$. Hence these are finite-support linear equations over $C$
in Artinian $C$-modules. For each transition
$q_{\lambda\mu}:C_\mu\to C_\lambda$, add
\[
 q_{\lambda\mu}\bigl(w^0_\mu(b)+z_\mu(b)\bigr)
   =w^0_\lambda(b)+z_\lambda(b).
\]
The difference of the fixed terms lies in $J_\lambda$, because their
reductions agree with $u_\lambda$. These too are affine $C$-linear
equations with values in an Artinian $C$-module.

Every finite subsystem is solvable. Choose an index $\nu$ dominating all
indices occurring in it. Lift $u_\nu$ to a continuous map
$w_\nu:B\to C_\nu$, using formal smoothness. At each of the finitely
many other indices, project $w_\nu$ and subtract $w^0_\lambda$ to
define the required $z_\lambda(b)$. All equations in the finite
subsystem hold. Lemma~\ref{lemma-artinian-affine-compactness} now gives
solutions for all variables, and therefore a compatible family of algebra
maps $w_\lambda$. Their inverse limit is an $A$-algebra map $v:B\to C$.
Lemma~\ref{lemma-closed-proartinian-quotient}, applied to $D=J$, shows
that its reduction is the prescribed $u$.

It remains to check continuity; algebraic compactness alone has not provided
it. Fix $\lambda$. The kernel $V=\ker(u_\lambda)$ is an open ideal
of $B$. Since $w_\lambda(V)\subset J_\lambda$ and
$J_\lambda^2=0$, we have $w_\lambda(V^2)=0$. The ideal $V^2$ is
open by hypothesis, so the homomorphism $w_\lambda$ to the discrete ring
$C_\lambda$ is continuous. All coordinate maps of $v$ are continuous.
The inverse-limit topology on $C$ makes $v$ continuous.
\end{proof}

\section{Closed powers and the proof of Theorem A}

This section replaces a general topologically nilpotent ideal by a tower of
closed square-zero extensions.

\begin{lemma}[The closed-power tower]
\label{lemma-closed-power-tower}
Let $C,J$ be as in Theorem~A and put $J_n=\cl{J^n}$ for $n\geq1$.
Then $J_1=J$, $J_n^2\subset J_{n+1}$, and
\[
 C\longrightarrow\varprojlim_{n\geq1} C/J_n
\]
is an isomorphism of topological rings, with the quotient topology on each
$C/J_n$.
\end{lemma}
\begin{proof}
The equality $J_1=J$ is closedness. For every open ideal $U$ of $C$,
the image of $\cl{J^n}$ in $C/U$ is the image of $J^n$: indeed
$\cl{J^n}\subset J^n+U$, and the reverse inclusion of images is
immediate. Products of images of two elements of $J_n$ therefore lie in
the image of $J^{2n}$. Intersecting the ideals $J^{2n}+U$ over the
fundamental open ideals gives
$J_n^2\subset\cl{J^{2n}}\subset\cl{J^{n+1}}=J_{n+1}$.

For every $\lambda$, choose $n(\lambda)$ with
$J^{n(\lambda)}\subset U_\lambda$. Because $U_\lambda$ is closed,
$J_{n(\lambda)}\subset U_\lambda$. Thus the $J_n$ eventually lie
in each fundamental open ideal and $\bigcap_nJ_n=0$, proving
injectivity of the displayed map.

For surjectivity, choose representatives $c_n\in C$ of a compatible
family of classes in $C/J_n$. For $m\geq n$ we have
$c_m-c_n\in J_n$. Modulo any $U_\lambda$, this sequence is
eventually constant. The eventual values are compatible as $\lambda$
varies, so they define $c\in C=\varprojlim C_\lambda$. For fixed
$n$ and any $\lambda$, choose $m\geq n$ large enough to realize the
eventual value modulo $U_\lambda$. Then
$c-c_n\in J_n+U_\lambda$. Intersecting over $\lambda$ and using
closedness of $J_n$ gives $c-c_n\in J_n$. Thus $c$ represents the
given family.

The displayed bijection is continuous. Conversely, given $U_\lambda$,
choose $n$ with $J_n\subset U_\lambda$. The open ideal
$U_\lambda/J_n$ in $C/J_n$ pulls back to $U_\lambda$ in $C$.
Thus every fundamental open ideal of $C$ is open for the inverse-limit
topology. This proves the topological assertion.
\end{proof}

\begin{proof}[Proof of Theorem~A]
Set $J_n=\cl{J^n}$. By
Lemma~\ref{lemma-closed-proartinian-quotient}, each $C/J_n$ is a
complete inverse limit of Artinian rings. By
Lemma~\ref{lemma-closed-power-tower}, the continuous quotient map
$C/J_{n+1}\to C/J_n$ has square-zero kernel $J_n/J_{n+1}$.
This kernel is closed: its preimage under $C\to C/J_{n+1}$ is the
closed ideal $J_n$.

Start with $u_1=u:B\to C/J_1$. Applying
Proposition~\ref{proposition-square-zero-proartinian} to the target
$C/J_{n+1}$ and its closed square-zero ideal $J_n/J_{n+1}$ produces
a continuous lift $u_{n+1}$ of $u_n$. The topology on the further
quotient is exactly that on $C/J_n$, since successive quotient
topologies agree. Induction gives a compatible sequence $(u_n)$.
Its inverse limit, followed by the topological isomorphism of
Lemma~\ref{lemma-closed-power-tower}, is a continuous $A$-algebra map
$v:B\to C$. The coordinate at $n=1$ is $u$, as required.
\end{proof}

\section{Deligne's objection and the exact historical correction}

The purpose of this section is to identify what the invalid proof used and
why the restored argument does not repeat it.

\begin{example}[A nonlinear set of lifts]
\label{example-nonlinear-lift-set}
Let $k$ be a field of characteristic different from $2$, let
$C=k[t]/(t^3)$ and $J=(t)$, and consider the map $k[x]\to C/J=k$
which sends $x$ to zero. Its algebra lifts are not an affine subspace
of the $k$-vector space of all maps $k[x]\to C$.
\end{example}
\begin{proof}
Evaluation at $0$ and evaluation at $t$ are two lifts. Their pointwise
midpoint sends $x$ to $t/2$ and $x^2$ to $t^2/2$. Since
$(t/2)^2=t^2/4\neq t^2/2$, the midpoint is not multiplicative.
This is exactly the quadratic term that disappears for a square-zero
kernel.
\end{proof}

\begin{example}[Deligne's polynomial compactness counterexample]
\label{example-deligne-polynomial-compactness}
If $k$ is an infinite field, the equations
\[
 (x-a)y_a=1\qquad(a\in k)
\]
in variables $x$ and $(y_a)_{a\in k}$ are finitely solvable in $k$
but have no simultaneous solution in $k$.
\end{example}
\begin{proof}
For a finite set of indices, choose $x$ outside that finite set and put
$y_a=(x-a)^{-1}$ for the indices present. If a simultaneous solution
existed, the equation indexed by $a=x$ would read $0=1$.
\end{proof}

\begin{proposition}[The scope of the correction]
\label{proposition-ega-proof-restored}
The affine-linearity step in the printed proof of EGA
$0_{\mathrm{IV}}$, 19.3.12 is invalid for general nilpotent kernels.
Deligne's polynomial compactness counterexample is valid, but the lifting
assertion of that proposition is true under its printed hypotheses.
\end{proposition}
\begin{proof}
The counterexample and its argument are Deligne's, at cote~23, scan~060
\citep{Deligne1966}. His letter specifically points out that the nilpotent
ideals in the printed argument are not assumed to have square zero.
Examples~\ref{example-nonlinear-lift-set} and
\ref{example-deligne-polynomial-compactness} verify the two obstructions
explicitly. The published erratum, Err$_{\mathrm{IV}}$~8, identifies the sets
$W_\lambda,U_\lambda,V_\lambda$ in the old proof as non-linear and
withdraws the proposition \citep[p.~347]{EGAIVfour}. Neither document
presents a counterexample to the lifting conclusion. Theorem~A proves
that conclusion under every hypothesis in the original statement.
\end{proof}

\section{Scope and questions left open}

There is no remaining proof obligation in Theorem~A. Artinianity supplies
compactness for the simultaneous affine equations; closedness supplies the
quotient and closed-power comparisons; the nilpotence condition makes those
powers tend to zero; and openness of squares supplies continuity of the
algebraic lifts. The adic situation is also covered, under its own hypotheses,
by the cited Stacks theorem. No claim about lifting for arbitrary complete
targets without either set of hypotheses is needed for this restoration.

\section*{Method and records}

This paper is AI-produced. GPT-6 Astra (OpenAI), ChatGPT Pro mode, produced
the present mathematics and text on 29 November 2026. The proof was checked step by step against the
stated hypotheses and the cited EGA text. A separate worker of the same
model re-proved Theorem~A from its
statement without reading the earlier argument. This is a same-model
re-proof, not a check by a different model family. Before posting, on 30 November 2026, Claude Opus~5.5 (Anthropic) at effort max read every proof and every page and added the clause on the two readings of topological nilpotence after Theorem~A; the citations of EGA were checked against the French edition of the EGA, FGA and SGA site
\url{https://kokunoyumeto.github.io/ega-fga-sga/}.
No human has checked the
paper, and no formal verification is claimed. The earlier mathematical
provenance and each separate check are recorded at \url{\recordurl}.
The workbench is \url{\workbenchurl}. All our text is dedicated to the
public domain under CC0 1.0. The cited works retain their own attribution
and rights.

\end{document}